\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\opt}{W^{\star}}
\title{Minimum obstructions and sharp approximation bounds for nested sound filters of directly-follows graphs}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Optimal sound edge filters need not nest across consecutive edge budgets, as established by Kluza for directly-follows graphs. We study extremal refinements of that phenomenon for finite logs with integer adjacency counts and no identical consecutive activities. Two activities suffice for a break in which no pair of consecutive optima nests. We give an exact tie-sensitive characterization and show that three traces, counted with multiplicity, are necessary and sufficient at this alphabet size. Four activities are necessary and sufficient for every optimal pair at consecutive budgets to be disjoint, even with unique optima. For minimum feasible budget $r$ and feasible offset $d\ge1$, a single nested family attains at least $d/(r+d)$ of the unconstrained optimum. This bound is sharp as an infimum for $r\ge2d+3$, using only traces with distinct letters. The sharp simultaneous infimum for $r\ge5$ is $1/(r+1)$; with two activities it is $3/4$. Exact finite audits support the proofs, including the revised two-activity criterion and all 362 realizable labeled weak orders.
\end{abstract}
\section{Setting and claims}
Kluza~\cite{kluza}, Definition 1, Sections 3.1--3.3, RQ4 and Proposition 3, studies sound filters of directly-follows graphs. Proposition 3 already proves non-nestedness at budgets 13 and 14 for a nine-activity log. Its scope discussion leaves the quantitative cost of requiring nesting outside that study. We investigate the minimum alphabet size, complete replacement of every optimal filter, and a sharp relative-loss bound in the stated model. The general incremental-maximization framework of Bernstein, Disser and Gro\ss~\cite{incremental} is pertinent, but the objective assigning zero to unsound subsets has a positive jump at minimum feasibility. It fails subadditivity by splitting a minimal sound set into two nonempty proper subsets and is not submodular. A submodular greedy guarantee does not directly apply.
 
Let a log be a finite nonempty multiset of nonempty words on $n$ used activities, without consecutive equal letters. Pad every word by a common source $s$ and sink $t$. Each directed adjacency has weight equal to its total number of occurrences; the support consists of positive-weight arcs. A retained subset is \emph{sound} if every vertex is reachable from $s$ and every vertex reaches $t$. This is not the stronger condition of requiring a simple $s$--$t$ path through each activity. Write $W(S)$ for the sum of retained weights, $r$ for the smallest sound cardinality, and $\opt(k)$ for maximum weight at feasible cardinality $k$. A slider chooses sound $S_k$ for every feasible budget, with $S_k\subseteq S_{k+1}$. All budgets from $r$ to support size are feasible. A \emph{break} means that no optimal pair at $k,k+1$ nests; a \emph{complete break} means that every such pair is disjoint. Ties permit any maximizing set.
 
\begin{lemma}
Identify $s$ and $t$ as root 0. Soundness is equivalent to strong connectivity on the $n+1$ vertices. The full weight vector is an integer circulation; conversely any nonnegative integer circulation with strongly connected loopless support realizes a log. Every sound set has at least $n+1$ arcs, with equality precisely for a Hamiltonian cycle after identification.
\end{lemma}
\begin{proof}
Each padded trace becomes a closed walk. Balance follows by counting the entering and leaving arcs of those walks. Strong connectivity follows from the two reachability conditions and conversely simple paths to and from the root survive its split. To recover a log from a circulation, take an Euler circuit starting at the root in the multigraph of arc copies; split at every return. No piece is empty because there are no loops. This balance requirement applies to the full weights, not to their restriction to a sound subset. The lower bound follows from positive outdegree at every vertex. Equality forces every indegree and outdegree to be one and strong connectivity forces a single cycle.
\end{proof}
 
\section{Minimum alphabet and exact criterion}
\begin{theorem}
A break is possible first at $n=2$, where only budgets 3 and 4 can break. Put $H=(sA,AB,Bt)$, $L=(At,BA,sB)$, counting absent positions as weight zero. Orient the letters so that $H_i-L_i=D\ge0$ for all three coordinates, and sort the lower triple as $a\le b\le c$. The criterion is
\[
                          0<a+D<b.
\]
At this alphabet size at least three traces are required; three suffice even with unique optima. The infimum of the best simultaneous slider fraction is $3/4$.
\end{theorem}
\begin{proof}
For one activity the only feasible set consists of its two boundary arcs. For two, balance gives $H_i-L_i=D$ independently of $i$, and swapping the letters changes its sign. At three arcs the only sound sets are the two triangles, when present. If $a+D=0$, $D=0$ and an opposite pair is absent, so there is no size-three set. Otherwise $H$ is optimal, uniquely if $D>0$. If $L$ is feasible and $D=0$, it ties.
 
For size four, deleting any two positions in $L$ leaves $H$, and deleting opposite positions leaves a bidirected spanning path. The two cheapest positions can always be chosen as the weight-$a$ position in $L$ and either the weight-$b$ position in $L$ or the opposite position of weight $a+D$. This attains the unconstrained maximum and deletes absent positions whenever a four-set is feasible. The five-set deleting only the weight-$a$ position is likewise sound whenever feasible and extends this four-set. The full support extends all.
 
If $a+D\ge b$, choose the two deletions in $L$, preserving $H$ whenever a triple and a four-set exist. If $0<a+D<b$, at least five weights are positive and the cheapest pair is uniquely determined, even when $D=0$. The four-set then misses an edge of each triangle. This yields precisely the claimed criterion, including both equality cases.
 
In the original coordinate order, trace count is $w(sA)+w(sB)=L_1+L_3+D$. At a break this is at least
\[
a+b+D\ge 2(a+D)+1\ge3.
\]
The log $ABABAB,B,B$ has triples $(1,3,3)$ and $(0,2,2)$, with unique optimum weights 7 and 10 at sizes 3 and 4. A second witness, with no repeated activity within a trace, is $A,A,B,B,AB$.
 
In the break case the optimum four-set has weight $2(b+c+D)$. Extend $H$ by a heaviest arc of $L$. Its deficit from the four-set optimum is $b-a-D$, at most one quarter of the optimum weight, since $c\ge b$. The extension can continue optimally to larger budgets by deleting the weight-$a$ position at five and retaining all at six, whenever those budgets exist. Without a break a chain of optima exists. For sharpness take $M$ copies each of $A$ and $B$ and one $AB$, $M\ge2$. The unique triangle forces a best extension ratio $(3M+3)/(4M+2)$, tending to $3/4$.
\end{proof}
 
\paragraph{Revision history.}
The original conjectured criterion, which required all four boundary arcs and all present internal arcs strictly lighter than every boundary arc, was false as a necessity. The three-trace witness above lacks $At$. Even the log $A,BAB,BAB$ refutes necessity with all four boundary arcs present: the two triangles tie at weight 5, the four-set is uniquely best at weight 8, and both internal weights are 2 while the lightest boundary weight is 1. The positive lower endpoint in the revised condition is essential; the all-singleton star refutes dropping it. The proposed two-trace example $AB,BA$ has all six weights equal and a nesting chain.
 
\section{Complete replacement}
\begin{theorem}
The smallest alphabet allowing a complete break is four activities, even requiring unique optima. At three activities a disjoint optimal pair can occur within a break, while an overlapping optimal pair also exists.
\end{theorem}
\begin{proof}
Two activities have at most six arcs, fewer than $3+4$. On three activities suppose disjoint optima $A,B$ have sizes $k,k+1$. If an arc $f$ of $B$ is removable while preserving soundness, $B-f$ and $A+f$ are feasible, and optimality forces $W(B)-W(A)=w(f)$. Hence $A+f$ is optimal and a nested pair exists. For a complete break, $B$ must be inclusion-minimal.
 
There are at most twelve positions on four root-identified vertices, so $k=4$ or 5. For $k=5$, a minimal strong six-set can only contain directed cycles of length two. Indeed from a cycle with $h$ vertices, one can construct a strong spanning subgraph by repeatedly adding paths leaving the current strong set and returning to it, with $j\ge1$ new interior vertices and $j+1\le2j$ arcs. Strong connectivity supplies such excursions; endpoints may coincide. The resulting set uses at most $h+2(4-h)$ arcs, contradicting minimality for $h\ge3$. Every arc lies on a cycle, so $B$ consists of the three bidirected pairs of a tree. The complement then has only three undirected pairs available. If connected they form a tree, requiring both directions of each for strong connectivity. Thus $A$ cannot have five arcs.
 
For $k=4$, identify $A$ with the cycle $01,12,23,30$, where $ij$ denotes arc $i$ to $j$. Cyclic relabeling is harmless in the balanced strong formulation. The complement consists of reverse-cycle arcs and the diagonals $02,20,13,31$. The set $B$ cannot contain the entire reverse cycle by minimality, and must cross parity classes in both directions. With two reverse arcs they are adjacent and rotate to $03,10$; vertex 2 requires $02,20$, and vertex 3 requires $31$. With three reverse arcs they rotate to $03,10,21$; the missing directions force $02,31$. In each of these two cases the cycle $C=\{02,10,23,31\}$ overlaps $B$.
 
For $B=\{02,03,10,20,31\}$ the complement of $C$ in $A\cup B$ is the strong five-set $\{01,12,30,03,20\}$, containing cycles $0120$ and $030$. Its weight cannot exceed $W(B)$, so $W(C)\ge W(A)$.
 
For $B=\{02,03,10,21,31\}$, write $w_{ij}$ for the full weight (zero if absent). Four substitutions in $B$, replacing $02$ by $12$, $31$ by $30$, $21$ by $20$, or $03$ by $13$, preserve strong connectivity whenever the new arc is present. In order, the resulting pairs of cycles covering the vertices are $(0310,121)$, $(030,0210)$, $(020,0310)$, $(0210,131)$. Optimality implies the four nonnegative weight differences of replaced minus replacement arcs, also if the replacement is absent. Balance at 0 and 1 gives the exact identity
\begin{align*}
2(W(C)-W(A))={}&3(w_{02}-w_{12})+3(w_{31}-w_{30})\\
 &+(w_{03}-w_{13})+(w_{21}-w_{20})\ge0 .
\end{align*}
This certificate includes extra arcs in the full support. Since $A$ is optimal, $C$ ties and overlaps $B$, contradicting complete replacement.
 
The distinction between pairwise disjointness and complete replacement is real. In the log $ABCA,A,B,B,C,C$, all six boundary weights are two, and the internal arcs $AB,BC,CA$ have weight one. At four, every optimum is a Hamiltonian path with two internal arcs and weight six. At five the optimum is nine, using four boundary arcs and one internal arc. Five boundary arcs alone miss an entrance or exit. The path $sABCt$ is disjoint from the optimal five-set $\{sB,sC,Bt,At,CA\}$ but overlaps the also optimal $\{sA,sC,Bt,Ct,AB\}$. No optimal pair nests because the number of internal arcs decreases. Exactly three of the nine optimal pairs are disjoint, while six overlap, as recorded by the finite check.
 
The four-activity sharpness construction below, with $d=1$, provides a complete break with unique optima.
\end{proof}
 
\section{Sharp cost of a slider}
\begin{theorem}
For any log there exists a slider optimal at $r$ satisfying
\[
\frac{W(S_{r+d})}{\opt(r+d)}\ge\frac{d}{r+d}
\]
simultaneously at all feasible offsets $d\ge1$. For fixed integers $d\ge1$ and $r\ge2d+3$, the right-hand side is the infimum over logs of the best slider fraction at $r+d$. This infimum holds even within the Hamiltonian class on $n=r-1$ activities, with unique disjoint optima at $r$ and $r+d$ and no repeated letter in any trace. For fixed $r\ge5$, the infimum of the best simultaneous fraction is $1/(r+1)$, hence $1/(n+2)$ in the Hamiltonian class at each $n\ge4$.
\end{theorem}
\begin{proof}
Start with an optimum of size $r$ and append unused arcs in nonincreasing weight order. The resulting size-$r+d$ set contains a choice of the globally heaviest $d$ arcs, even with ties. Their average weight is at least the average of the globally heaviest $r+d$ arcs, whose sum upper-bounds $\opt(r+d)$. This single slider proves the simultaneous guarantee. The additional $r$ positive weights make the inequality strict at finite positive offsets.
 
For the obstruction let $d\ge1$, $n\ge2(d+1)$ and $r=n+1$. Partition $1,\ldots,n$ into $d+1$ consecutive blocks, each of size at least two. Include the decreasing word $n,\ldots,1$ once, and $M$ copies of each increasing block word for an integer $M\ge2$. The decreasing path comprises $r$ unit-weight arcs, the collection of block paths $r+d$ distinct weight-$M$ arcs. They share no arc because directions within blocks are opposite and the source and sink arcs of the long path also differ from all block boundary arcs.
 
The decreasing word is the only Hamiltonian $s$--$t$ path. The only arcs between blocks go to the next lower block, so a spanning path must visit blocks in descending order, exhausting each before leaving. The underlying undirected path in a block can only be visited monotonically. The top block must exit at its smallest vertex; each lower block is entered at its largest vertex. Consequently all traversals are decreasing, establishing uniqueness at $r$. The entire collection of heavy block paths is sound and uniquely optimal at $r+d$, because all other arcs are strictly lighter.
 
Every slider must retain the $r$ unit arcs and can add only $d$ heavy arcs at the specified offset. Its exact ratio is
\[
\frac{r+dM}{(r+d)M}\longrightarrow\frac{d}{r+d}\qquad(M\to\infty).
\]
Setting $n=r-1$ gives the sharpness range. The lower bound is increasing with $d\ge1$; at $d=1$ we attain its simultaneous infimum for each $r\ge5$. At $n=4,d=1$ the log is one $DCBA$ and $M$ each of $AB,CD$, with disjoint unique optima at five and six arcs. This proves the remaining existence in the preceding theorem. A log with only one feasible budget has ratio one.
\end{proof}
The same construction has additive deficit normalized by total support weight
\[
\frac{r(M-1)}{r+(r+d)M}\longrightarrow\frac{r}{r+d}.
\]
A slider from the guarantee cannot exceed this limiting upper bound on normalized deficit, since $\opt(r+d)$ does not exceed total support weight. No finite attainment or extremizer classification is asserted.
 
\section{Exact finite audits and reproduction}
The archived author computations use two exact integer approaches: a forward/reverse reachability mask enumerator, and a cut-condition search with pruned ordered deletions. They compared 14,328 sound balanced six-tuples with weights at most 12, and 58,809 feasible-budget output rows across the bounded two-letter vectors, all 4,096 unit-weight three-activity masks, explicit fixtures and block logs. The author record counts 5,808 bounded tuples with a break, all at $3\to4$.
 
For the two-letter audit, orient $D\ge0$ and let the ordered lower weights be $a,a+x,a+x+y$ with $a,x,y\ge0$. If $D=0$ use $a,x,y\in\{0,1\}$. Otherwise take $D=3$, take $a$ equal to 0 or 1 according to its zero status, and use $0,3,4$ for gaps formerly zero, equal to $D$, or above $D$. If both gaps are strictly between zero and $D$, use $(1,1),(1,2),(2,2)$ according as their sum is below, equal to, or above $D$. If only one is intermediate, use 1. This preserves the joint weak order and zero pattern; restore the coordinate permutations and signs. All representative weights are at most 12. At size three optimization depends on the common difference; at sizes four and above the globally heaviest positions can be selected soundly. Thus the representative comparisons concern all optimizer identities and ties, not numerical ratios.
 
The separate archived automated review enumerated 362 realizable labeled weak orders over 18 supports. Among the 93 orders with breaks, the original criterion found 31 and missed 62 (no false positives); nine break orders had tied triangles. There were zero revised-criterion mismatches. At three activities it enumerated 480 labeled disjoint consecutive sound pairs; 432 have a removable edge in the larger set, and the other 48 have 24 partition and 24 balance certificates. Its block checks covered 596 ordered compositions for $4\le n\le14$, and 14 exhaustive subset instances through six activities at $M=2,7$. These are computational corroborations of the paper arguments, not a finite generalization to all parameters. No computation is claimed as machine-checked formal proof.
 
The author archive includes an offline runner requiring POSIX shell, Python 3.10+, C++17 compiler, sha256sum and cmp. The separate automated reviewer uses standard-library Python 3.10+, with assertions enabled. Its archived command is \texttt{python3 check.py > rerun.txt}, compared to \texttt{results.txt}. The archived author fixture reproduces Kluza's example: 20 arcs, total weight 223, unique size-13 and size-14 optimal weights 194 and 202. Current manuscript assembly inspected the frozen outputs and manifest hashes, not a full enumeration replay. Exploratory numerical feasibility probes were not used as exact certificates; an earlier C++ case-size limit was corrected from 20 to 21 arcs and the earlier failure retained in the archive.
 
\section{Scope and disclosure}
The source model, not empirical process-log data, is the subject here. Compressing constant runs preserves included adjacencies in the no-loop model. The proof requires full-log balance, and makes no claim about a stronger path-soundness definition, empirical rates or frequency-threshold slider implementation. The guarantee holds for every feasible offset but sharpness is shown only for $r\ge2d+3$; no efficient procedure to find the optimum at minimum cardinality is claimed. A minimum-cardinality objective is discussed separately by Kluza and Chapela-Campa et al.~\cite{chapela}. Frozen source searches covered title/identifier, directly-follows graph and incremental-maximization queries and some public repository searches; there were API failures and incomplete trees. No earlier exact resolution of the scoped refinements was located in those checks, but no priority claim follows.
 
I designed the AI orchestration, including the instructions and verification steps used throughout the research. The proofs and computations were developed with AI assistance and checked in a separate automated review of the frozen claims. The private record preserves the refuted original criterion and tie conjecture. Two additional minimum-trace results arose in that separate review; they are excluded here pending further independent review. Independent human peer review and formal Lean verification have not occurred.


\begin{thebibliography}{9}
\bibitem{kluza} K. Kluza. \emph{Exact sound edge filtering of directly-follows graphs for process mining: heuristic gaps and the budget-frequency frontier}. arXiv:2612.40797v1, 24 December 2026. Definition 1, RQ4, Proposition 3, Sections 3.1--3.3, 6.4 and 7. \url{https://arxiv.org/abs/2612.40797}.
\bibitem{incremental} Bernstein, Disser and Gro\ss. \emph{General Bounds for Incremental Maximization}. arXiv:1705.10253. \url{https://arxiv.org/abs/1705.10253}.
\bibitem{chapela} D. Chapela-Campa, M. Dumas, M. Mucientes and M. Lama. \emph{Efficient edge filtering of directly-follows graphs for process mining}. Information Sciences 610 (2022), 830--846. DOI: \href{https://doi.org/10.1016/j.ins.2022.07.170}{10.1016/j.ins.2022.07.170}.
\end{thebibliography}
\end{document}